\documentclass[reqno,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\hypersetup{pdftitle={Growth series, expansion and transport of mass along generators},
    pdfsubject={Contributor: Sławomir Borzdyński}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\wn}[1]{\lVert#1\rVert_{w}}

\begin{document}
\title[Growth series and transport]{Growth series, expansion and transport of mass along generators}
\author[Contributor: S. Borzdyński]{\NoCaseChange{Contributor: Sławomir Borzdyński}}
\date{December 29, 2026}
\thanks{\textbf{AI disclosure.} AI systems generated the mathematics, proofs and \LaTeX{} source under the contributor's supervision.
OpenAI Codex found the formula for the quadratic defect, the reduction to transports, the example in the cyclic group of order $8$ and the growth criterion.
Anthropic's Claude suggested the question answered by that example, found the expansion criterion for finite groups, searched the literature, wrote the paper and prepared the partial Lean verification.
Codex then reviewed the manuscript, derived the dual formula and its applications to trees and finite groups, and extended the growth comparison, the tests and the Lean verification.
The paper has not been independently refereed.}

\begin{abstract}
    Let $A$ be a finite subset of a group with $e\in A$ and let $r>1$.
    We normalize a finite tuple of vectors in a Banach space to have weak $\ell^2$ norm one and apply to each vector an isometry representing a letter of $A$.
    How closely can the resulting tuple approximate $\sqrt r$ times an orthogonal transformation of the original tuple?
    If we compare the squared Euclidean norms of the two tuples evaluated on functionals in the dual unit ball, the optimal error is $(r-1)/Z_A(r)$, where $Z_A(r)=\sum_g r^{-|g|_A}$.
    For the vectors themselves we give two formulas for the optimal error $D_A(r)$, one in terms of transport along edges and the other in terms of weights on vertices.
    The regular Hilbert space representation gives the same infima as arbitrary isometric representations on Banach spaces.
    In a finite group we bound $D_A(r)$ in terms of expansion and compute it for every alphabet missing two elements when the order is at least five.
    The smallest group order at which symmetric generating sets containing the identity and having the same growth series can give different vector defects is eight.
\end{abstract}

\subjclass[2020]{Primary 20F65; Secondary 05C21, 20F69, 46B04}
\keywords{growth series, word growth, Cayley graph, transport of mass, expansion, isometric representation, Gap Conjecture}
\maketitle

\section{Introduction}

Let $\Gamma$ be a group and let $A\subseteq\Gamma$ be finite with $e\in A$.
We write $P$ for the monoid generated by $A$ and $|g|_A$ for the length of the shortest word in $A$ which represents $g\in P$.
Inverses are not added to $A$ automatically.
The ball $B_n=A^n$ has $\gamma(n)$ elements, and we put
$$
    Z_A(r)=\sum_{g\in P}r^{-|g|_A}\in[1,\infty]\qquad(r>1).
$$

We compare this series with two quantities defined by isometries.
A \emph{system} over $A$ consists of a real Banach space $X$, a representation $\pi$ of $\Gamma$ by surjective linear isometries of $X$, an integer $m\ge1$, letters $s_1,\dots,s_m\in A$, possibly repeated, and vectors $u_1,\dots,u_m\in X$.
We put $y_i=\pi(s_i)u_i$ and for $f\in X^*$ we write $u(f)=(f(u_i))_i$ and $y(f)=(f(y_i))_i$, which are vectors in $\R^m$ with the Euclidean norm $\abs{\,\cdot\,}$.
Finally, let
$$
    \wn u=\sup_{\norm f\le1}\abs{u(f)}
    =\sup_{\abs b=1}\Bigl\|\sum_ib_iu_i\Bigr\|.
$$
We always assume that $\wn u=1$.
For $r>1$ let
$$
    E_A(r)=\inf\sup_{\norm f\le1}\bigl|r\abs{u(f)}^2-\abs{y(f)}^2\bigr|,\qquad
    D_A(r)=\inf\wn{y-\sqrt r\,Ru},
$$
where the infima run over all systems over $A$ and, for $D_A$, also over all orthogonal $m\times m$ matrices $R$.
In particular, there is no bound on $m$.
We write $E_A^H$ and $D_A^H$ for the infima over the systems in the real Hilbert space $\ell^2(\Gamma)$ with $(\pi(s)F)(g)=F(gs)$.
The individual lengths are preserved, but the weak norm of the tuple may increase.
The defect in $E_A(r)$ is zero for a given system exactly when the one in $D_A(r)$ is zero for some $R$.
Indeed, equality of the squared norms makes $u(f)\mapsto y(f)/\sqrt r$ a well-defined linear isometry on the range of $u(\cdot)$, and it extends to an orthogonal map of $\R^m$.

\begin{theorem}\label{thm:square}
    For each group $\Gamma$, finite $A\subseteq\Gamma$ with $e\in A$ and $r>1$ we have
    $$
        E_A(r)=E_A^H(r)=\frac{r-1}{Z_A(r)},
    $$
    where the right side is $0$ if the series diverges.
\end{theorem}

For the second quantity we use the following notion.
A \emph{transport} along $A$ is a finitely supported function $m:\Gamma\times\Gamma\to[0,\infty)$ such that $m(h,g)>0$ implies $h\in gA$.
We think of $m(h,g)$ as a mass moved from $h$ to $g$ and put
$$
    X_h=\Bigl(\sum_gm(h,g)\Bigr)^{1/2},\qquad
    Y_g=\Bigl(\sum_hm(h,g)\Bigr)^{1/2}.
$$

\begin{theorem}\label{thm:vector}
    In the situation of Theorem~\ref{thm:square} we have
    \begin{equation}\label{eq:transport}
        D_A(r)=D_A^H(r)=\inf\Bigl\{\max_{g\in\Gamma}\abs{Y_g-\sqrt r\,X_g}:\max_gX_g=1\Bigr\},
    \end{equation}
    where the infimum is over transports along $A$.
    Moreover, for $1<q<r$,
    \begin{equation}\label{eq:sandwich}
        \frac{(r-q)(q-1)}{q\,Z_A(q)}\le D_A(r)^2\le\frac{r-1}{Z_A(r)}.
    \end{equation}
\end{theorem}

The transport formula is a minimization over edges.
We next give a dual formula on vertices.
It uses only the monoid $P$, even when the letters are not symmetric.

Write $a=\sqrt r$, $b=r-1$.
For a weight $w:P\to(0,1]$ with $w_e=1$ put
\begin{equation}\label{eq:weight}
    v_h=\max\{w_g:g\in P,\ h\in gA\}.
\end{equation}
Thus $v_h$ is the largest weight of a possible destination in $P$ for mass sent from $h$.
Call $w$ admissible if $v_h<rw_h$ for each $h\in P$, and let
\begin{equation}\label{eq:cost}
    C_A(r)=\inf_w\sum_{h\in P\setminus\{e\}}\frac{w_h v_h}{rw_h-v_h},
\end{equation}
where the infimum is over admissible weights.

\begin{theorem}\label{thm:dual}
    For every $A$ and $r$ as above,
    \begin{equation}\label{eq:dual}
        D_A(r)=\frac{b}{a+\sqrt{1+bC_A(r)}}.
    \end{equation}
    The right side is understood to be zero if $C_A(r)=\infty$.
    Otherwise the infimum in \eqref{eq:cost} is attained.
\end{theorem}

A choice of weights gives a lower bound for $D_A$, while a transport gives an upper bound.
On finite balls we construct a transport from a minimizing weight.
Radial weights give a sharp bound in terms of $|A|$.
Equality detects free monoids in the general case and trees in the symmetric case (Proposition~\ref{prop:tree}).

For finite groups even weights taking only two values give information beyond the growth series.
We use $x_+=\max(x,0)$.

\begin{theorem}\label{thm:finite}
    Let $\Gamma$ be a finite group of order $n$, $e\in A\subseteq\Gamma$ and $r>1$.
    Then
    \begin{equation}\label{eq:finite}
        D_A(r)\ge\frac{b}{a+\sqrt n}.
    \end{equation}
    Equality holds if and only if
    \begin{equation}\label{eq:expansion}
        |SA^{-1}|\ge r|S|\qquad\text{for each }S\subseteq\Gamma\setminus A.
    \end{equation}
    More precisely, for each such $S$, with $s=|S|$ and $t=|SA^{-1}\setminus S|$,
    \begin{equation}\label{eq:cut}
        D_A(r)\ge\frac{b}{a+\sqrt{n-(\sqrt{bs}-\sqrt t)_+^2/r}}.
    \end{equation}
\end{theorem}

The bound \eqref{eq:cut} is exact for $S=\Gamma\setminus A$ whenever $|A|=n-2$ and $n\ge5$.
This gives an example in which the growth series fails to determine the vector defect.

\begin{corollary}\label{cor:eight}
    In the additive group $\Z/8$ let
    $$
        A=\{0,1,2,4,6,7\},\qquad B=\{0,1,3,4,5,7\}.
    $$
    Both sets are symmetric and $Z_A(r)=Z_B(r)=1+5r^{-1}+2r^{-2}$ for all $r>1$.
    We have
    $$
        D_A(r)=D_B(r)\quad(1<r\le3),\qquad
        D_A(r)<D_B(r)\quad(r>3).
    $$
    No two symmetric generating sets containing the identity in groups of order less than eight have the same growth series and different vector defects, even if the groups may differ.
\end{corollary}

For longer words the decay of the vector defect detects the following growth bounds.
Let $D(L)=D_{A^L}(r)$ and $H(L)=\max\{0,-\log D(L)\}$, where $H(L)=\infty$ if $D(L)=0$.

\begin{theorem}\label{thm:growth}
    Fix $r>1$ and let $0<\beta<1$ and $p=\beta/(1-\beta)$.
    \begin{enumerate}
        \item $\log\gamma(n)=O(n^\beta)$ if and only if $H(L)=O(L^p)$.
        More precisely, for $c_*=\limsup_{n\to\infty}n^{-\beta}\log\gamma(n)$,
        \begin{equation}\label{eq:constant}
            \limsup_{L\to\infty}\frac{H(L)}{L^p}
            =\frac{1-\beta}{2}\Bigl(\frac{\beta}{\log r}\Bigr)^p c_*^{1/(1-\beta)}.
        \end{equation}
        If the limsup defining $c_*$ is a limit, so is the one in \eqref{eq:constant}.
        \item There is $c>0$ with $\log\gamma(n)\ge cn^\beta$ for all large $n$ if and only if there is $c>0$ with $H(L)\ge cL^p$ for all large $L$.
        \item For $d\ge0$ we have $\gamma(n)=O(n^d)$ if and only if there is $c>0$ with $D(L)\ge cL^{-d/2}$ for all $L\ge1$.
    \end{enumerate}
    The same holds for $D^H_{A^L}(r)$.
\end{theorem}

For $\beta=1/2$ we have $p=1$.
In this case, the stronger form of Grigorchuk's Gap Conjecture \cite[Conjecture 4]{Gr2014} says that a finitely generated group which is not virtually nilpotent has growth at least $\exp(\sqrt n)$, up to the usual equivalence.
By part (2) and Gromov's theorem on polynomial growth, this is equivalent to saying that for each finite symmetric generating set $A\ni e$ of a group of nonpolynomial growth the numbers $D_{A^L}(r)$ decay at least exponentially in $L$.
This is a reformulation and we do not make progress on the conjecture.
See \cite{Gr2026} for a recent account of its reductions.

In the proof of Theorem~\ref{thm:square} we use a tree of shortest words.
Lyons \cite[Theorem 1.1 and Section 3]{Ly1995} used a geodesic spanning tree given by lexicographically first shortest words to identify the critical bias for transience on a Cayley graph.
Here any choice of parents along shortest words gives a finite transport with constant quadratic defect on the ball.
The formulas for the vector defect also take account of how different words can lead to the same vertex.

The accompanying Lean~4 file checks the strict comparison in Corollary~\ref{cor:eight} at $r=7/2$ for transports.
It uses an explicit plan for $A$ and a separate upper bound for the mass at $0$ for $B$ under unit error.
It also verifies \eqref{eq:point} and the finite version of the dual bound \eqref{eq:weak} on arbitrary finite graphs.

\section{Reduction to transports}

Left translations of $\Gamma$ preserve the relation $h\in gA$.
Thus a transport may be moved so that any given point becomes $e$.

\begin{proposition}\label{prop:reduction}
    We have \eqref{eq:transport} and
    $$
        E_A(r)=E_A^H(r)=\inf\Bigl\{\max_g\abs{rX_g^2-Y_g^2}:\max_gX_g=1\Bigr\},
    $$
    where the infimum is over transports along $A$.
\end{proposition}

\begin{proof}
    Let a system be given.
    The unit sphere of $\R^m$ is compact, so there is a unit vector $b$ with $\norm{\sum_ib_iu_i}=1$.
    A functional $f$ of norm one which norms this vector satisfies $\abs{u(f)}=1$.
    For $g\in\Gamma$ put $F(g)=(f(\pi(g)u_i))_i$ and $G(g)=(f(\pi(g)y_i))_i$.
    Since $f\circ\pi(g)$ has norm at most one, $\abs{F(g)}\le1$ and
    $$
        \abs{G(g)-\sqrt r\,RF(g)}\le\wn{y-\sqrt r\,Ru},
    $$
    and similarly for the difference of squares.
    Moreover, $\abs{F(e)}=1$ and $G_i(g)=F_i(gs_i)$.

    Let $\Gamma_0$ be the subgroup generated by $A$, let $|\cdot|$ be the word length on $\Gamma_0$ for $A\cup A^{-1}$, and let $\chi_n(g)=\max(1-|g|/n,0)$ for $g\in\Gamma_0$ and $\chi_n(g)=0$ otherwise.
    For each $i$ and $h$ we move the mass $\chi_n(h)^2F_i(h)^2$ from $h$ to $hs_i^{-1}$.
    This is a transport along $A$ with $X_h=\chi_n(h)\abs{F(h)}$, so that $\max X=X_e=1$.
    The function $\chi_n$ changes by at most $1/n$ along each edge.
    Hence $Y_g=\abs{(\chi_n(gs_i)F_i(gs_i))_i}$ differs from $\chi_n(g)\abs{G(g)}$ by at most $\sqrt m/n$.
    By the reverse triangle inequality
    $$
        \abs{Y_g-\sqrt r\,X_g}\le\chi_n(g)\abs{G(g)-\sqrt r\,RF(g)}+\frac{\sqrt m}n.
    $$
    Since $\abs{G(g)}\le\sqrt m$, we also have
    $$
        \bigl|rX_g^2-Y_g^2-\chi_n(g)^2(r\abs{F(g)}^2-\abs{G(g)}^2)\bigr|\le\frac{3m}n.
    $$
    When $n\to\infty$, both infima over transports are at most the infima over systems.

    Conversely, let $m$ be a transport with $\max X=1$.
    For each pair with $m(h,g)>0$ take one coordinate, with the vector and the letter
    $$
        u_{h,g}=\sqrt{m(h,g)}\,\delta_h\in\ell^2(\Gamma),\qquad s_{h,g}=g^{-1}h\in A.
    $$
    Then $y_{h,g}=\sqrt{m(h,g)}\,\delta_g$.
    For $f=(f_g)\in\ell^2(\Gamma)$ we get
    $$
        \abs{u(f)}^2=\sum_gX_g^2f_g^2,\qquad \abs{y(f)}^2=\sum_gY_g^2f_g^2.
    $$
    Hence $\wn u=1$ and the defect of squares is $\max_g\abs{rX_g^2-Y_g^2}$.
    For the other defect write $u(f)=\sum_gf_gU_g$ and $y(f)=\sum_gf_gV_g$.
    The vectors $U_g$ are pairwise orthogonal with $\abs{U_g}=X_g$, and the vectors $V_g$ are pairwise orthogonal with $\abs{V_g}=Y_g$.
    We add coordinates with zero vectors and the letter $e$, so that the number of coordinates is at least the number of $g$ with $X_g+Y_g>0$.
    Then there are orthonormal vectors $v_g$, for these $g$, with $V_g=Y_gv_g$, and an orthogonal matrix $R$ with $RU_g=X_gv_g$.
    Therefore
    $$
        \wn{y-\sqrt r\,Ru}=\sup_{\norm f\le1}\Bigl|\sum_gf_g(Y_g-\sqrt r\,X_g)v_g\Bigr|=\max_g\abs{Y_g-\sqrt r\,X_g}.
    $$
    So the infima over systems in $\ell^2(\Gamma)$ are at most the infima over transports.
\end{proof}

\begin{remark}
    The number of coordinates cannot be bounded in advance in $\ell^2(\Gamma)$.
    If $\wn u=1$ in a Hilbert space, then $\sum_i\norm{u_i}^2\ge1$, and the Hilbert--Schmidt norm of $y-\sqrt r\,Ru$ is at least $(\sqrt r-1)(\sum_i\norm{u_i}^2)^{1/2}$.
    Hence $\wn{y-\sqrt r\,Ru}\ge(\sqrt r-1)/\sqrt m$.
    In particular, zero is never attained there, even if $Z_A(r)=\infty$.
\end{remark}

\section{The growth series}

\begin{lemma}\label{lem:lower}
    Let $q>1$ and let a transport along $A$ satisfy $\max X=1$ and $qX_g^2\le Y_g^2+\varepsilon$ for all $g$.
    Then $\varepsilon\ge(q-1)/Z_A(q)$.
\end{lemma}

\begin{proof}
    Summing over the finite support shows that $\varepsilon>0$, since the total masses sent and received agree.
    We may thus assume that $Z_A(q)<\infty$ and, after translation, that $X_e=1$.
    Let $M_n=\sum_{g\in B_n}X_g^2$.
    The mass which arrives in $B_n$ comes from $B_nA=B_{n+1}$.
    Hence
    $$
        qM_n\le\sum_{g\in B_n}Y_g^2+\varepsilon\gamma(n)\le M_{n+1}+\varepsilon\gamma(n).
    $$
    We multiply by $q^{-n-1}$ and sum over $n\ge0$.
    Since $M_n\le\gamma(n)$ and $q^{-n}\gamma(n)\to0$, the terms involving $M_n$ telescope to $M_0=1$.
    On the right we have
    $$
        \sum_{n\ge0}q^{-n-1}\gamma(n)=\sum_{g\in P}\sum_{n\ge|g|_A}q^{-n-1}=\frac{Z_A(q)}{q-1},
    $$
    which gives the claim.
\end{proof}

\begin{lemma}\label{lem:tree}
    For each $\varepsilon>(r-1)/Z_A(r)$ there is a transport along $A$ with $\max X=1$ and $0\le rX_g^2-Y_g^2\le\varepsilon$ for all $g$.
\end{lemma}

\begin{proof}
    Fix $N$ and for each $h\in B_N\setminus\{e\}$ choose a parent $p(h)\in B_N$ with $|p(h)|_A=|h|_A-1$ and $h\in p(h)A$.
    This gives a tree on $B_N$ with root $e$.
    Let $T_g$ be the set consisting of $g$ and its descendants, let $Z_N=\sum_{h\in B_N}r^{-|h|_A}$ and $\varepsilon_N=(r-1)/Z_N$.
    Define $w(e)=1$ and
    $$
        w(g)=\frac{\varepsilon_N}r\sum_{h\in T_g}r^{|g|_A-|h|_A}\qquad(g\in B_N\setminus\{e\}).
    $$
    For $h\in T_g$ the element $g^{-1}h$ has length $|h|_A-|g|_A$, since a shorter word would give a shorter word for $h$.
    Different $h$ give different elements, so the sum is at most $Z_N$ and $w(g)\le(r-1)/r<1$.
    We move the mass $w(h)$ from $h$ to $p(h)$ for $h\ne e$, and we leave the mass $w(e)=1$ at $e$, which is allowed since $e\in A$.
    For $g\ne e$ in $B_N$ the definition of $w$ gives
    $$
        rw(g)-\sum_{p(h)=g}w(h)=\varepsilon_N.
    $$
    The children of $e$ send the mass $\varepsilon_N(Z_N-1)$ to $e$, so that at $e$ we also get
    $$
        r-1-\varepsilon_N(Z_N-1)=\varepsilon_N.
    $$
    Outside $B_N$ both $X$ and $Y$ vanish.
    Since $\varepsilon_N\to(r-1)/Z_A(r)$, the lemma follows.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:square} and~\ref{thm:vector}]
    Theorem~\ref{thm:square} follows from Proposition~\ref{prop:reduction} and Lemmas~\ref{lem:lower} and~\ref{lem:tree}.
    Formula \eqref{eq:transport} is contained in Proposition~\ref{prop:reduction}.
    The transport in Lemma~\ref{lem:tree} satisfies $Y_g\le\sqrt r\,X_g$ and
    $$
        (\sqrt r\,X_g-Y_g)^2\le(\sqrt r\,X_g-Y_g)(\sqrt r\,X_g+Y_g)\le\varepsilon,
    $$
    which proves the upper bound in \eqref{eq:sandwich}.
    For the lower bound let $\max X=1$ and $\abs{Y_g-\sqrt r\,X_g}\le\delta$ for all $g$.
    By the Cauchy--Schwarz inequality
    $$
        rX_g^2\le(Y_g+\delta)^2\le\frac rqY_g^2+\frac r{r-q}\delta^2,
    $$
    so that $qX_g^2\le Y_g^2+\frac q{r-q}\delta^2$.
    Lemma~\ref{lem:lower} gives $\frac q{r-q}\delta^2\ge(q-1)/Z_A(q)$.
\end{proof}

\section{A formula in terms of vertex weights}\label{sec:dual}

Recall that $a=\sqrt r$ and $b=r-1$.
For $u,v>0$ with $v<ru$ put
$$
    \Phi(u,v)=\frac{uv}{ru-v}.
$$
The following identity explains both the cost in \eqref{eq:cost} and the recovery of a transport from a minimizing weight.
If $X,Y\ge0$ and $aX\le Y+1$, then
\begin{equation}\label{eq:point}
    vX^2-uY^2\le\frac vr(Y+1)^2-uY^2
    =\Phi(u,v)-\frac{ru-v}r\Bigl(Y-\frac v{ru-v}\Bigr)^2.
\end{equation}
Equality with $\Phi(u,v)$ holds exactly when
\begin{equation}\label{eq:recover}
    X=\frac{au}{ru-v},\qquad Y=\frac v{ru-v}.
\end{equation}
In particular $\Phi(u,v)$ is the supremum over $Y\ge0$ of the middle expression in \eqref{eq:point}.
It is therefore jointly convex in $(u,v)$ and increasing in $v$.
As each $v_h$ is a maximum of linear functions, \eqref{eq:cost} is a convex minimization problem.

\begin{proof}[Proof of Theorem~\ref{thm:dual}]
    By scaling the masses, $1/D_A(r)$ is the supremum of $\max X$ over transports with
    \begin{equation}\label{eq:unit}
        \abs{Y_g-aX_g}\le1\qquad(g\in\Gamma).
    \end{equation}
    We allow the supremum to be infinite.
    Translate a transport so that $M=\max X=X_e$.
    For any admissible weight $w$ with $v$ as in \eqref{eq:weight}, we have
    $$
        \sum_{g\in P}w_gY_g^2\le\sum_{h\in P}v_hX_h^2,
    $$
    since all mass arriving in $P$ comes from $P$.
    As $w_e=v_e=1$, \eqref{eq:point} gives
    \begin{equation}\label{eq:weak}
        Y_e^2-M^2\le\sum_{h\in P\setminus\{e\}}(v_hX_h^2-w_hY_h^2)
        \le\sum_{h\in P\setminus\{e\}}\Phi(w_h,v_h).
    \end{equation}
    For $M\ge1/a$ the left side is at least
    $$
        (aM-1)^2-M^2=b\Bigl(M-\frac ab\Bigr)^2-\frac1b.
    $$
    Thus $bM\le a+\sqrt{1+bC_A(r)}$, which also holds for $M<1/a$.

    To prove the opposite inequality, first restrict the problem \eqref{eq:cost} to $V=B_N$, taking the maxima in \eqref{eq:weight} over $g\in V$ only.
    Denote the minimum by $C_N$.
    In fact $v_h\ge w_h$ because loops are allowed, and $w_h\ge r^{-|h|_A}$ by following a shortest word from $e$ to $h$.
    Consequently a minimizing sequence in the finite cube has a limit along a subsequence, and no denominator can vanish there, since the constant weight $1$ has finite cost.
    Fix such a minimizer $w$.

    The same $w$ minimizes the sum even if we drop the upper bounds $w_h\le1$ and keep $w_e=1$.
    Indeed, truncation at $1$ preserves admissibility and cannot increase any summand.
    Where $w_h\le1$ this follows by monotonicity in $v_h$, and where $w_h>1$ the old cost is at least $w_h/b$ and the new one is $1/b$.

    For $h\in V\setminus\{e\}$ define $X_h,Y_h$ by \eqref{eq:recover} with $u=w_h$, $v=v_h$.
    Near $w$ the objective is the maximum of the finitely many smooth functions
    $$
        J_\tau(w)=\sum_{h\in V\setminus\{e\}}\Phi(w_h,w_{\tau(h)}),
        \qquad \tau(h)\in V,\quad h\in\tau(h)A .
    $$
    In each maximizing choice $\tau$ we have $w_{\tau(h)}=v_h$ for every $h$.
    At the point $(u,v)$ the partial derivatives of $\Phi$ are $-Y^2$ and $X^2$, respectively, with $X,Y$ as in \eqref{eq:recover}.
    Thus the derivative of such a $J_\tau$ in the coordinate $g\ne e$ is
    $$
        \sum_{\tau(h)=g}X_h^2-Y_g^2 .
    $$
    The convex hull of these gradients in the free coordinates contains zero.
    Otherwise a separating hyperplane gives a direction in which all maximizing functions strictly decrease, and the others stay below the old maximum for a sufficiently small step.

    Take a convex combination giving zero.
    With the same coefficients combine the plans sending $X_h^2$ from $h$ to $\tau(h)$ for $h\ne e$.
    Each $g\ne e$ in $V$ receives exactly $Y_g^2$.
    Each used edge satisfies $w_{\tau(h)}=v_h$, so the mass arriving at $e$ is
    $$
        \sum_{h\in V\setminus\{e\}}(v_hX_h^2-w_hY_h^2)=C_N.
    $$
    Add a loop of mass $M_N^2$ at $e$, where $M_N=(a+\sqrt{1+bC_N})/b$.
    Since $M_N^2+C_N=(aM_N-1)^2$, we have $aX_g-Y_g=1$ on $V$ and zero outside.
    In particular, $1/D_A(r)\ge M_N$.

    It remains to check that $C_N\uparrow C_A(r)$.
    Restriction decreases the maxima and discards nonnegative terms, so the sequence is increasing and bounded above by the infimum in \eqref{eq:cost}.
    If its limit is finite, take a diagonal subsequence of minimizers converging on the countable set $P$.
    The lower bounds $r^{-|h|_A}$ persist.
    Each maximum involves only finitely many neighbors, and a zero denominator would again force unbounded costs.
    Passing to the limit in any finite subsum shows that the limiting weight has total cost at most $\lim_N C_N$.
    This proves the formula and attainment when the cost is finite.
\end{proof}

\begin{remark}\label{rem:unique}
    If $P=\Gamma$ is finite, the construction gives an optimal transport.
    After fixing the error at one and a maximum at $e$, all optimal transports have the same masses sent and received at each vertex.
    Indeed, equality is necessary throughout \eqref{eq:weak} for any minimizing weight, so \eqref{eq:recover} fixes both quantities off $e$.
    At $e$ we have $X_e=(a+\sqrt{1+bC_A(r)})/b$ and $Y_e=aX_e-1$.
\end{remark}

Weights depending only on the distance from $e$ give a useful comparison.
For $1<q<r$ take $w_h=q^{-|h|_A}$.
A shortest word shows that $v_h=qw_h$ for $h\ne e$, and hence
\begin{equation}\label{eq:radial}
    C_A(r)\le\frac q{r-q}\bigl(Z_A(q)-1\bigr).
\end{equation}
This also shows that $D_A(r)>0$ whenever $Z_A(r)<\infty$.
Indeed, in this case $\gamma(n)r^{-n}\to0$, so $\gamma(k)<q^k$ for some $k$ and some $1<q<r$.
By submultiplicativity $Z_A(q)<\infty$.
Conversely, if $Z_A(r)=\infty$, then \eqref{eq:sandwich} gives $D_A(r)=0$.

\begin{proposition}\label{prop:tree}
    Let $d=|A|-1\ge1$.
    Suppose first that $r>d$.
    Then
    \begin{equation}\label{eq:free}
        D_A(r)\ge
        \frac{b}{a+\sqrt{1+bd/(a-\sqrt d)^2}},
    \end{equation}
    with equality if and only if $A\setminus\{e\}$ freely generates $P$ as a monoid.

    If $A=A^{-1}$ and $d\ge2$, the bound with $\sqrt{d-1}$ in place of $\sqrt d$ in \eqref{eq:free} holds for all $r>d-1$.
    Equality holds exactly when the undirected Cayley graph on $P$, with loops removed, is a tree.
\end{proposition}

\begin{proof}
    Put $k=d$ in the first case and $k=d-1$ in the second.
    The sphere of radius $j\ge1$ has at most $dk^{j-1}$ elements, since in the symmetric case we may exclude immediate reversals.
    Taking $q=\sqrt{rk}$ in \eqref{eq:radial} gives
    $$
        C_A(r)\le\frac{dq}{(r-q)(q-k)}=\frac d{(a-\sqrt k)^2}.
    $$
    If one sphere is smaller, the inequality is strict.
    Equality of all sphere sizes means that every word being counted is shortest and distinct words represent different vertices.
    This gives exactly the conditions stated above.

    In either extremal case use the resulting rooted tree with $d$ children at the root and $k$ at each other vertex.
    Fix $N$, put $x_{N+1}=0$ and define
    $$
        x_j=\frac{1+\sqrt k\,x_{j+1}}a\qquad(j=N,\dots,1).
    $$
    Each vertex at level $j$ sends $x_j^2$ to its parent, so $aX-Y=1$ off the root in $B_N$.
    The root receives $dx_1^2$ before adding its loop as in the proof of Theorem~\ref{thm:dual}.
    Since $x_1\to1/(a-\sqrt k)$, these transports give the reverse bound.
\end{proof}

\section{Finite groups}\label{sec:finite}

We first bound the effect of a single set with small expansion.
A weight taking only two values suffices.

\begin{proof}[Proof of Theorem~\ref{thm:finite}]
    The weight $1$ in \eqref{eq:cost} gives $C_A(r)\le(n-1)/b$.
    For a nonempty $S\subseteq\Gamma\setminus A$ put $T=SA^{-1}\setminus S$, $s=|S|$, $t=|T|$.
    We have $S\cup T=SA^{-1}$ since $e\in A$, and $e\notin SA^{-1}$ since $S$ misses $A$.
    Give its vertices weight $\lambda$ and the remaining vertices weight $1$, where $1/r<\lambda\le1$.
    For $h\in S$ all possible destinations have weight $\lambda$.
    For $h\in T$ their weights are at most $1$.
    Restricting to $P$ can only decrease the cost, so
    \begin{equation}\label{eq:cutcost}
        1+bC_A(r)\le n-s-t+s\lambda+\frac{bt\lambda}{r\lambda-1}.
    \end{equation}
    If $bs>t>0$, take $\lambda=(1+\sqrt{bt/s})/r$.
    The right side becomes $n-(\sqrt{bs}-\sqrt t)^2/r$.
    If $t=0$, let $\lambda\downarrow1/r$.
    For $bs\le t$ take $\lambda=1$.
    Theorem~\ref{thm:dual} gives \eqref{eq:cut}, and equality in \eqref{eq:finite} requires \eqref{eq:expansion}.

    Conversely, suppose \eqref{eq:expansion} holds.
    In units of $1/b^2$, assign supply $r$ to each source $h\ne e$, demand $1$ to each destination $g\ne e$ and demand $(n-1)b$ to $e$.
    The totals agree.
    By the max-flow min-cut theorem, it suffices to check that each set $S$ of sources has supply at most the demand in $SA^{-1}$.
    Indeed, connect a new source and sink to the two classes with the prescribed capacities and give the allowed intermediate edges capacity greater than the total supply.
    If $S$ misses $A$, this is \eqref{eq:expansion}.
    Otherwise $SA^{-1}$ contains both $S$ and $e$, so its demand is at least $|S|+(n-1)b\ge r|S|$.

    Returning to the original units, we have $X_g=a/b$, $Y_g=1/b$ for $g\ne e$, and $e$ receives $(n-1)/b$.
    Add a loop of mass $M^2$ at $e$, where $M=(a+\sqrt n)/b$.
    Then $M^2+(n-1)/b=(aM-1)^2$, so \eqref{eq:unit} holds and the bound is attained.
\end{proof}

We give a condition under which a single set determines the answer for every $r>1$.
For the rest of this section put
$$
    S=\Gamma\setminus A,\qquad T=SA^{-1}\setminus S,\qquad s=|S|,\quad t=|T|.
$$
Thus $T$ consists of the letters which can receive mass from outside $A$.
The remaining letters form the subgroup
\begin{equation}\label{eq:stabilizer}
    A\setminus T=\{g:gA=A\}=\{g:gS=S\}.
\end{equation}
Indeed, $g\notin SA^{-1}$ means that $gA\subseteq A$, hence $gA=A$.

\begin{proposition}\label{prop:values}
    Suppose $s,t>0$ and that one unit from each vertex of $S$ can be sent along $A$ to $T$ so that each vertex of $T$ receives $s/t$.
    Then
    \begin{equation}\label{eq:exact}
        D_A(r)=\frac{b}{a+\sqrt{n-(\sqrt{bs}-\sqrt t)_+^2/r}}
        \qquad(r>1).
    \end{equation}
\end{proposition}

\begin{proof}
    For every $U\subseteq S$ the assumed plan uses at least $t|U|/s$ destinations in $T$ for the mass from $U$.
    Since $UA^{-1}$ also contains $U$, \eqref{eq:expansion} holds for $bs\le t$.
    This proves \eqref{eq:exact} in that range.

    Suppose $bs>t$ and put $z=(1+\sqrt{s/(bt)})/a$.
    At each vertex of $S$ leave mass $1/b^2$ and send $1/b$ according to the given plan.
    Each vertex of $T$ sends $z^2$ to $e$.
    At each vertex of $A\setminus(T\cup\{e\})$ leave $1/b^2$ and send $1/b$ to $e$.
    Thus $X=a/b$ and $Y=1/b$ off $T\cup\{e\}$, while on $T$ we have $X=z$ and $Y=\sqrt{s/(bt)}=az-1$.
    The mass $K$ received at $e$ satisfies
    $$
        1+bK=n-s-t+btz^2=n-\frac{(\sqrt{bs}-\sqrt t)^2}r .
    $$
    Adding the loop of mass $((a+\sqrt{1+bK})/b)^2$ gives error one and attains the bound \eqref{eq:cut}.
\end{proof}

\begin{corollary}\label{cor:two}
    If $n\ge5$ and $|A|=n-2$, then \eqref{eq:exact} holds with $s=2$ and $t=n-2-|\{g:gA=A\}|$.
    The subgroup in this formula has order $1$ or $2$.
\end{corollary}

\begin{proof}
    The subgroup in \eqref{eq:stabilizer} acts freely on $S$, so its order divides two.
    If its order is two, each of the two sources can reach all of $T$, since its $n-2$ destinations avoid the subgroup.
    If its order is one, $t=n-3\ge2$ and each source misses at most one vertex of $T$.
    Each can therefore reach at least $t/2$ vertices, and together they reach all of $T$.
    The same flow criterion as above gives the required plan.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:eight}]
    Both alphabets have more than half the elements of the group, so every element is a sum of two letters from either alphabet.
    Translation by $4$ interchanges the two missing letters $2,6$ for $B$, whereas no nonzero translation preserves $\{3,5\}$ for $A$.
    Hence $t=5$ for $A$ and $t=4$ for $B$.
    Corollary~\ref{cor:two} gives equality for $1<r\le3$ and strict inequality for all $r>3$.
    In particular, at $r=7/2$ we get
    $$
        \begin{aligned}
            D_A(r)&=\frac{5/2}{\sqrt{7/2}+\sqrt8}\approx0.531999,\\
            D_B(r)&=\frac{5/2}{\sqrt{7/2}+\sqrt{8-2(\sqrt5-2)^2/7}}\approx0.532318.
        \end{aligned}
    $$

    For minimality consider two symmetric generating sets containing the identity in groups of order at most seven.
    The growth series determines both the order $n$ and the degree $d=|A|-1$ of the connected simple Cayley graph.
    A graph isomorphism preserves the transport problem, since all loops are allowed.
    For $d\le2$ the connected graph is a point, an edge or a cycle.
    For $d=n-1$ or $d=n-2$ it is complete or the complement of a perfect matching.
    For $d=n-3$ the complement is a disjoint union of cycles of equal length by vertex transitivity.
    The only ambiguity is $n=6$, with a six-cycle or two triangles.
    These cases exhaust the possibilities since $nd$ is even.

    In the ambiguous case $S$ consists of the two neighbors of $e$ in the complement.
    For two triangles, each member of $S$ can send to all three vertices of the other triangle.
    For a six-cycle, each can send to two of those three vertices, with one common destination.
    In both cases $t=3$ and one can send $2/3$ to each destination, splitting the common demand equally in the second case.
    Proposition~\ref{prop:values} gives the same answer for all $r>1$.
\end{proof}

The example persists in every cyclic group of order $n\ge8$ divisible by four.
Omit the pair $\{\pm1\}$ for the first alphabet and $\{\pm n/4\}$ for the second.
The two growth series are $1+(n-3)r^{-1}+2r^{-2}$.
The stabilizers again have orders one and two, so the second defect is strictly larger exactly when $r>(n-2)/2$.

\section{Long words}

\begin{proof}[Proof of Theorem~\ref{thm:growth}]
    For $t>0$ put $Z(t)=\sum_{g\in P}e^{-t|g|_A}$.
    Since $|g|_{A^L}=\lceil|g|_A/L\rceil$, for each $u>1$ we have
    $$
        u^{-1}Z\Bigl(\frac{\log u}L\Bigr)\le Z_{A^L}(u)\le Z\Bigl(\frac{\log u}L\Bigr).
    $$
    Fix $q\in(1,r)$.
    By \eqref{eq:sandwich} there are positive constants $c,C$, which depend on $q$ and $r$ only, with
    \begin{equation}\label{eq:laplace}
        \frac c{Z((\log q)/L)}\le D(L)^2\le\frac C{Z((\log r)/L)}\qquad(L\ge1).
    \end{equation}
    By \eqref{eq:transport} this holds also for $D^H_{A^L}(r)$.
    It remains to compare $\gamma$ with $Z(u/L)$ for fixed $u>0$.
    We use
    \begin{equation}\label{eq:markov}
        Z(u/L)\ge e^{-un/L}\gamma(n)\qquad(n\ge0).
    \end{equation}

    (1) For $u,c>0$ put
    $$
        K(u,c)=(1-\beta)(\beta/u)^p c^{1/(1-\beta)}.
    $$
    Maximizing $cx^\beta-ux/L$ over $x\ge0$ gives $K(u,c)L^p$ at $x=(c\beta L/u)^{1/(1-\beta)}$.
    We claim that
    \begin{equation}\label{eq:limsup}
        \limsup_{L\to\infty} L^{-p}\log Z(u/L)=K(u,c_*),
    \end{equation}
    where the right side is extended to $c_*=0,\infty$ by limits.

    Indeed, if $c>c_*$ and $0<\eta<u$, then $\gamma(n)\le C_1\exp(cn^\beta)$ for all $n$, whence
    $$
        Z(u/L)\le\sum_{n\ge0}e^{-un/L}\gamma(n)
        \le C_1\exp\bigl(K(u-\eta,c)L^p\bigr)\sum_{n\ge0}e^{-\eta n/L}.
    $$
    The last sum is $O(L)$.
    Letting $\eta\downarrow0$ and $c\downarrow c_*$ gives the upper bound when $c_*<\infty$.
    For $0<c<c_*$ choose arbitrarily large $n$ with $\log\gamma(n)\ge cn^\beta$ and take $L$ to be the nearest integer to $un^{1-\beta}/(c\beta)$.
    By \eqref{eq:markov} we have
    $$
        L^{-p}\log Z(u/L)\ge L^{-p}(cn^\beta-un/L)=K(u,c)+o(1).
    $$
    This proves \eqref{eq:limsup}, since $Z(u/L)\ge1$.
    If $\log\gamma(n)\ge cn^\beta$ for all large $n$, take instead the nearest integer to $(c\beta L/u)^{1/(1-\beta)}$ for $n$.
    The same lower bound then holds for all large $L$.

    By \eqref{eq:laplace} and \eqref{eq:limsup}, the limsup in \eqref{eq:constant} lies between $K(\log r,c_*)/2$ and $K(\log q,c_*)/2$.
    Let $q\uparrow r$.
    The assertion about limits follows from the lower bound for all large $L$.

    (2) The forward implication follows from this last lower bound with $u=\log r$.
    Conversely, suppose that $\log\gamma(n)\ge cn^\beta$ for all large $n$ fails for each $c>0$.
    Then there are $N\to\infty$ such that $\theta_N=\max(1,\log\gamma(N))$ satisfies $\theta_N=o(N^\beta)$.
    Let $u=\log q$ and $L=\lfloor uN/(2\theta_N)\rfloor$, which tends to infinity.
    If $jN\le|g|_A<(j+1)N$, then $e^{-u|g|_A/L}\le e^{-2j\theta_N}$, and by submultiplicativity of $\gamma$ there are at most $e^{(j+1)\theta_N}$ such $g$.
    Hence
    $$
        Z(u/L)\le\sum_{j\ge0}e^{(j+1)\theta_N-2j\theta_N}\le\frac{e^{\theta_N}}{1-e^{-1}}.
    $$
    Moreover, $\theta_N/(N/\theta_N)^p=(\theta_N/N^\beta)^{1/(1-\beta)}\to0$.
    So $\log Z(u/L)=o(L^p)$ for these $L$, and by the lower bound in \eqref{eq:laplace} also $H(L)=o(L^p)$ for them.

    (3) Let $\gamma(n)\le C_1(1+n)^d$.
    We divide $P$ into the sets $jL\le|g|_A<(j+1)L$ and get
    $$
        Z(u/L)\le\sum_{j\ge0}e^{-uj}C_1(1+(j+1)L)^d=O(L^d).
    $$
    The lower bound in \eqref{eq:laplace} gives $D(L)\ge cL^{-d/2}$.
    Conversely, by \eqref{eq:markov} with $n=L$ and the upper bound in \eqref{eq:laplace} we get $\gamma(L)\le e^uZ(u/L)\le C_2D(L)^{-2}=O(L^d)$ for $u=\log r$.
\end{proof}


\begin{thebibliography}{9}
    \bibitem{Gr2014} R. Grigorchuk, {\it On the Gap Conjecture concerning group growth}, Bull. Math. Sci. {\bf 4} (2014), 113--128.
    \bibitem{Gr2026} R. Grigorchuk, {\it On the reduction of GAP Conjecture to certain classes of groups and around}, arXiv:2611.16279v1 (2026).
    \bibitem{Ly1995} R. Lyons, {\it Random walks and the growth of groups}, C. R. Acad. Sci. Paris S\'er. I Math. {\bf 320} (1995), 1361--1366.
\end{thebibliography}
\end{document}